\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Canonical dimension and recovery depth}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Canonical Dimension and Recovery Depth of a Fixed Variety over Number Fields},
  pdfkeywords={Canonical dimension, recovery depth, incompressibility, number fields}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\ol}{\overline}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Jac}{Jac}
\newcommand{\W}{\mathcal W}

\newcommand{\N}{\mathbb N}
\newcommand{\rat}{\dashrightarrow}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\cdim}{cdim}
\DeclareMathOperator{\trdeg}{trdeg}

\begin{document}
\title{Canonical Dimension and Recovery Depth\\of a Fixed Variety over Number Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which field extensions allow a fixed variety to be compressed by a rational self-map? For any computably enumerable set of quadratic fields we construct a smooth projective twelvefold over \(\Q\) whose canonical dimension is one over the fields in the set and twelve over all other quadratic fields. The variety is of general type and has maximal Albanese dimension. Its point predicate on algebraic extensions of \(\Q\) and on extensions of the completions of \(\Q\) agrees with that of a curve independent of the set. We prove a more general realization theorem for simultaneous root conditions over number fields of degree prime to three. The same dichotomy holds for the minimum dimension of a finite-type presentation of the point predicate and for its recovery depth. A single projective comparison scheme detects incompressibility over every subfield of the compositum of the quadratic fields.
\end{abstract}


\section{Introduction}

Let \(p_0,p_1,\ldots\) be the odd primes in increasing order. Choose a computably enumerable (c.e.) but undecidable set \(S\subseteq\N=\{0,1,\ldots\}\). We construct one smooth projective variety \(Y/\Q\) of dimension twelve with
\[
 \cdim(Y_{\Q(\sqrt{p_i})})=
 \begin{cases}1&i\in S,\\12&i\notin S.\end{cases}
\]
The only input to this decision problem is the field. In particular, there is no algorithm that takes \(i\) and decides whether \(Y_{\Q(\sqrt{p_i})}\) admits a rational self-map with image of dimension less than twelve. None of these fields gives a point on \(Y\). Even the table of point existence over \emph{all} number fields is the same for every choice of \(S\).

\subsection{Three measures of dimension}

Throughout, fields have characteristic zero. For a smooth projective geometrically integral variety \(X/k\), let \(\cdim(X)\) be the minimum dimension of the image closure of a rational self-map over \(k\). We call \(X\) \emph{incompressible} when this equals \(\dim X\). The index \(\ind(X)\) is the gcd of the degrees of its closed points.

For a finite-type \(k\)-scheme \(V\), its point predicate is the rule
\(P_V(F)=[V(F)\ne\varnothing]\) on all field extensions \(F/k\). We write \(Q\le P\) if \(Q(F)\) implies \(P(F)\) for every such \(F\). For any nonzero predicate \(P\) of this form, define its \emph{intrinsic dimension} by
\[
 d(P)=\min\{\dim V: V\text{ is a finite-type }k\text{-scheme with } P_V=P\}.
\]
The finite-type condition is essential. The disjoint union of \(\Spec\kappa(v)\) over all points \(v\) of \(V\) would otherwise give a zero-dimensional presentation.

The \emph{recovery depth} \(\gamma(P)\) is the least \(r\in\N\) such that every finite-type point predicate \(Q\le P\) satisfies
\[
  \left(\forall F/k,\ \trdeg_k F\le r\ \Longrightarrow\
            Q(F)=P(F)\right)\quad\Longrightarrow\quad Q=P.
\]
Thus all fields of transcendence degree at most \(r\) are tested, and the conclusion concerns every field extension. Lemma~\ref{l:dim} gives \(\gamma(P_X)\le d(P_X)=\cdim(X)\). We will prove the reverse inequality for recovery depth in the examples by constructing a comparison scheme that agrees with \(X\) below the critical degree.

\subsection{The realization theorem}

Fix \(b\ge1\) and polynomials \(G_i(A,Z)\in\Z[A,Z]\), \(1\le i\le b\), monic of positive degree in \(Z\). Call a list \(\W\subseteq\Z^b\) admissible if in each row \(\boldsymbol c\) some \(G_i(c_i,Z)\) has no rational root. We allow the empty list. Consider the condition
\begin{equation}\label{eq:rule}
  \mathcal R_{\W}(L)\quad\Longleftrightarrow\quad
  \exists\boldsymbol c\in\W\ \ \forall i\in\{1,\ldots,b\}\
              \exists z_i\in L\quad G_i(c_i,z_i)=0.
\end{equation}
Choose a uniform enumeration \((\W_s)_{s\in\N}\) of the admissible c.e.\ lists in which each program occurs infinitely often. The rational root test lets us filter inadmissible rows out of the outputs of a universal enumeration. A dummy index supplies the repetitions. Put \(\W_s=\varnothing\) for \(s\in\Q\setminus\N\) and write \(\mathcal L=\{L/\Q:[L:\Q]<\infty,\ 3\nmid[L:\Q]\}\).

\begin{theorem}\label{t:main}
For each \(n\ge12\) and each fixed choice of the \(G_i\), there are a smooth projective geometrically integral curve \(C/\Q\) of index three and genus \(g\ge2\), a nonempty open \(U\subseteq\A^1_\Q\), and a smooth projective family over \(U\) of geometrically integral \(n\)-folds with a morphism to \(C\). For every \(s\in U(\Q)\), write \(\pi:Y=Y_s\to C\) for the resulting map.
\begin{enumerate}
\item \(Y\) is of general type and maximal Albanese dimension, and is incompressible over \(\Q\). We have \(P_Y(F)=P_C(F)\) whenever \(F/\Q\) is algebraic or \(F\) is an extension of a completion of \(\Q\).
\item For every \(L\in\mathcal L\), the index of \(Y_L\) is three and
\begin{equation}\label{eq:profile}
   \gamma(P_{Y_L})=d(P_{Y_L})=\cdim(Y_L)=
   \begin{cases}
    1&\mathcal R_{\W_s}(L),\\
    n&\text{otherwise}.
   \end{cases}
\end{equation}
The first case is equivalent to each of the following conditions.
\begin{itemize}[leftmargin=1.6em,itemsep=1pt,topsep=2pt]
\item The morphism \(\pi_L\) has a section.
\item \(Y_L\) contains a geometrically integral closed curve of geometric genus at most \(2g-2\).
\end{itemize}
Every curve as in the second condition is the image of a section.
\item The assertions in \textup{(ii)} for the index, \(d\), \(\cdim\), sections and curves hold for directed unions of fields in \(\mathcal L\). The equality for \(\gamma\) also holds for every subfield of the compositum of all quadratic extensions of \(\Q\).
\end{enumerate}
\end{theorem}

Passing to \(U\) discards at most finitely many integer indices. Thus once \(n\) and the polynomials are fixed, one family and one curve suffice. A list selects a single rational fiber. Formula~\eqref{eq:profile} then holds for that fiber simultaneously over \emph{all} \(L\in\mathcal L\), with no upper bound on \([L:\Q]\).

\begin{corollary}\label{c:quad}
Let \(S\) be any c.e.\ set of signed squarefree integers other than \(0,1\). For each \(n\ge12\) there are a fiber \(Y\) as above and a projective scheme \(A\to Y\) over \(\Q\) such that, for every signed squarefree \(d\ne0,1\) and \(L=\Q(\sqrt d)\),
\[
 d\in S\quad\Longleftrightarrow\quad \cdim(Y_L)=1
 \quad\Longleftrightarrow\quad P_{A_L}=P_{Y_L}.
\]
For \(d\notin S\) the least transcendence degree at which these two predicates differ is \(n\), and \(L(Y)\) witnesses it. The curve \(C\) can be fixed independently of \(S\).
\end{corollary}
\begin{proof}
Take \(G_1(A,Z)=Z^2-A\) and the list \(S\). A quadratic field contains the required square root exactly when it is the corresponding field. Apply Theorems~\ref{t:main} and~\ref{t:depth} with \(D=2\) in the latter.
\end{proof}

\subsection{Context and proof strategy}

Canonical dimension measures compression by rational maps. Its prime-local variants allow correspondences of multiplicity prime to a given prime \cite{KarpenkoICM,KR}. The identity \(d(P_X)=\cdim(X)\) is closely related to the treatment of existential formulas in \cite[Lemmas~6.8 and~6.10, Corollary~6.23]{DDF}. Theorem~\ref{t:depth} goes on to construct a single comparison scheme that detects incompressibility through many changes of constants.

Poonen \cite[Theorem~1.3]{PoonenFamily} realizes the rational points of an open in a projective variety over a number field as the image of the rational points of a regular projective variety. Ganz \cite{GanzQuot} encodes a c.e.-complete set in a quotient problem with a varying parameter. In a related multiquadratic construction \cite[Theorem~C]{GanzQuartic}, an intermediate field encodes a set through integral points on a sequence of quartics. Our input is the field, and we test compression of a single variety selected in advance.

The recovery question and the use of Weil restriction for comparison come from \cite{LiDepth}. The section construction in \cite{LiSection} already realizes simultaneous root conditions over \(\mathcal L\). In that construction the base curve has a rational point and every closed fiber has a point over its residue field. Thus its total space has a rational point and canonical dimension zero, even when there is no section. We retain the integer tests and elliptic differentials but change the base and control all rational self-maps. The obstruction using two function fields in \cite{LiDim} treats varying fibers over one ground field. We need that obstruction to persist over every field in \(\mathcal L\) for which the prescribed root condition fails. We give the required arguments in full.

The main difficulty is to rule out compressions of intermediate dimension. We build a fibration over \(C\) in which the root condition gives a section. When the condition fails, points over two auxiliary function fields must land in disjoint fibers of a morphism to \(\PP^1\). Over the first field every point requires at least \(n-1\) parameters. An image of dimension \(n-1\) would therefore have to lie entirely in the first fiber, contradicting the second test.

The proof uses the following steps.
\begin{enumerate}
\item Section~\ref{sec:depth} gives the recovery bound independently of the geometric construction.
\item Sections~\ref{sec:ar}--\ref{sec:curve} encode the integer witnesses and prepare the two function fields. A specialization theorem of Moret-Bailly \cite{MB} allows one elliptic coordinate to record all the witnesses.
\item Sections~\ref{sec:norm} and~\ref{sec:cut} realize the root condition by a hypersurface and retain it on a smooth model. The ten-dimensional hypersurface in \(E\times\PP^1\times\PP^9\) and two curve coordinates account for the bound \(n\ge12\). We make no optimality claim.
\item Section~\ref{sec:proof} proves the theorem and compares the prime-local invariants. Section~\ref{sec:applications} treats multiquadratic extensions and sparse sequences of number fields.
\end{enumerate}

\section{Detecting incompressibility by one comparison}\label{sec:depth}

A point of a finite-type scheme descends to a field of bounded transcendence degree. To see that one sometimes needs the full bound, we construct a family of quadrics over an open of \(X\) after a finite extension of constants. Points over fields of small transcendence degree will lift to the resulting comparison scheme. At the generic point we will obtain an anisotropic form, and birationality of dominant self-maps will rule out lifts over every other possible image of the generic point.

\begin{lemma}\label{l:dim}
Over any field of characteristic zero, every nonzero finite-type point
predicate \(P\) satisfies
\(\gamma(P)\le d(P)\). For a smooth projective geometrically integral
variety \(X\) we have \(d(P_X)=\cdim(X)\).
\end{lemma}
\begin{proof}
Take a finite-type presentation \(V\) of \(P\) of dimension \(r=d(P)\).
If \(P(F)\) holds, the image \(v\in V\) of a chosen \(F\)-point gives a subfield \(\kappa(v)\subseteq F\) of transcendence degree at most \(r\) over \(k\). Any competitor \(Q\le P\) agreeing through degree \(r\) holds over \(\kappa(v)\), hence over \(F\). This proves the first assertion.

The reduced image closure \(Z\) of a rational self-map of \(X\) represents \(P_X\) by inclusion and Lang--Nishimura applied to \(X\rat Z\) \cite[Theorem~3.6.11]{Poonen}. Thus \(d(P_X)\le\cdim(X)\). Conversely a presentation of dimension \(d(P_X)\) has a \(k(X)\)-point. As above this gives an intermediate field \(F\) of transcendence degree at most \(d(P_X)\) with \(P_X(F)\) true. The resulting map \(\Spec k(X)\to\Spec F\to X\) is the generic value of a rational self-map with image dimension at most \(d(P_X)\).
\end{proof}

Let \(k\) now be a number field. For \(D\ge1\), write \(k^{(D)}\) for the compositum in \(\bar k\) of
all extensions of \(k\) of degree at most \(D\). Even \(k^{(2)}\) has
subfields of arbitrarily large finite degree.

\begin{theorem}[A uniform competitor]\label{t:depth}
Let \(X/k\) be smooth, projective and geometrically integral of general type and dimension \(n>0\). For each \(D\ge1\) there is a finite disjoint union \(A\) of smooth projective integral \(k\)-varieties, equipped with a morphism \(A\to X\), such that
\[
    P_A(F)=P_X(F)\qquad(\operatorname{trdeg}_k F<n).
\]
For every intermediate field \(k\subseteq L\subseteq k^{(D)}\) the
following alternatives hold.
\begin{enumerate}
\item If \(\cdim(X_L)<n\), then \(P_{A_L}=P_{X_L}\) on all extensions
of \(L\). This implication holds for any algebraic \(L/k\).
\item If \(\cdim(X_L)=n\), then \(A(L(X))=\varnothing\) and
\(\gamma(P_{X_L})=d(P_{X_L})=n\).
\end{enumerate}
In particular the numerical equalities in \textup{(ii)} hold whenever \(L\) is
a number field over \(k\) and \(X_L\) is incompressible, by taking
\(D\ge [L:k]\).
\end{theorem}

\begin{proof}
\hd{A common completion}
Fix a finite place \(v\) of odd residue characteristic. In an algebraic closure of \(k_v\) let \(W\) be the compositum of all extensions of degree at most \(D\). It is finite. Indeed there is a unique unramified extension of each residue degree. The remaining totally ramified extension is generated by a root of an Eisenstein polynomial \cite{SerreLocal148}. For a fixed degree the Eisenstein coefficient tuples form a compact set, on which the extension up to isomorphism is locally constant by Krasner's lemma. Each extension has only finitely many embeddings.

Fix an embedding \(\bar k\hookrightarrow\overline{k_v}\) extending \(k\hookrightarrow k_v\). For any \(T/k\) of degree at most \(D\) in \(\bar k\), the compositum \(k_vT\) inside \(\overline{k_v}\) has degree at most \(D\) over \(k_v\). Consequently the image of the entire field \(k^{(D)}\) lies in \(W\).

Choose a number field \(E/k\) containing \(\sqrt{-1}\), with a point
\(x\in X(E)\) and a completion \(E_w\) containing \(W\). To do this,
approximate a defining polynomial of \(W/k_v\) over \(k\) and use
Krasner's lemma, then adjoin the coordinates of a closed point and
\(\sqrt{-1}\). In \(E\) choose a uniformizer \(\pi\) at \(w\) and a
unit \(u\) there with nonsquare residue. The form
\[
 q=\langle1,-u\rangle\otimes\langle1,-\pi\rangle
\]
is anisotropic over \(E_w\), since the nonzero values of the first
factor have even valuation.

\hd{Agreement in small transcendence degree}
Take regular parameters \(t_1,\ldots,t_n\) of \(X_E\) at \(x\).
Choose a nonempty affine open \(U\subseteq X\) over which all \(t_j\) are units on \(U_E\). This is possible since \(X_E\to X\) is finite and the loci where some \(t_j\) fails to be a unit have dimension less than \(n\). On \(U_E\) take the projective quadric defined by
\[
       \Phi=q\otimes\bigotimes_{j=1}^n\langle1,-t_j\rangle .
\]
Take its Weil restriction along \(U_E\to U\)
\cite[\S7.6, Theorem~4]{BLR}. The restriction is projective over \(U\)
by descent of the Segre embedding of the conjugate quadrics, with
Galois acting by permutation of factors. Let \(A_0\) be the disjoint union of its closure in \(X\times\PP^m\) and the reduced complement of \(U\) in \(X\).

A point of \(U(F)\) lifts to \(A_0(F)\) if and only if the specialized form is isotropic over \emph{each} field factor of \(F\otimes_k E\). For \(\trdeg_k F<n\), descend the coefficients in each factor to a finitely generated field over \(E\) of transcendence degree \(r\le n-1\). The form has \(n+1\ge r+2\) binary Pfister factors followed by a binary form, and \(\sqrt{-1}\in E\). Poonen's isotropy bound \cite[Proposition~A.3]{Uniform} applies. The complement supplies all points outside \(U\).

Replace \(A_0\) by a finite disjoint union \(A\) of smooth projective integral varieties over \(A_0\) without changing its point predicate. Resolve each reduced irreducible component isomorphically over its smooth locus \cite{Hir}. Repeat on the closed complement of the open of \(A_0^{\mathrm{red}}\) consisting of smooth points on just one component. The dimension drops at each stage. Every field-valued point lifts at some stage, and the resulting morphism to \(X\) factors through \(A_0\).

\hd{Compression}
If \(X_L\) compresses, the image closure in Lemma~\ref{l:dim} has dimension less than \(n\) and represents \(P_{X_L}\). Every point on it descends to an intermediate field of transcendence degree less than \(n\) over \(L\), hence also over \(k\) for algebraic \(L/k\). The agreement just proved gives \textup{(i)}.

\hd{The generic point}

Suppose \(X_L\) is incompressible. Any \(L(X)\)-point of \(A\) would
project to a dominant rational self-map of \(X_L\). This map is
birational. Indeed pullback is injective on pluricanonical sections by
separability and extends across the indeterminacy locus by smoothness
and regularity in codimension one. It is therefore an automorphism of
each such space. A sufficiently divisible pluricanonical system is
birational by general type, and the induced projective linear map on
its image is an automorphism. Applying the inverse field automorphism
to the putative point, we can assume it lies over the identity generic
point.

Let \(\iota:L\hookrightarrow W\subseteq E_w\) be the chosen embedding. Geometric integrality extends it to \(\iota:L(X)\hookrightarrow E_w(X)\). The map
\[
 L(X)\otimes_k E\longrightarrow E_w(X),\qquad a\otimes b\longmapsto\iota(a)b
\]
selects one field factor. A point over the identity generic point maps into \(A_0\) above \(U\), so it gives an isotropic vector for \(\Phi\) over this factor and hence over \(E_w(X)\). No disjointness of \(L\) and \(E\) is required.

Completion at \(x\) embeds this field into \(E_w((t_1))\cdots((t_n))\). An anisotropic
form over a field has only even valuations on its nonzero values after
extension to a Laurent series field, by reducing a vector after
dividing by the lowest coordinate power. Tensoring with
\(\langle1,-t_j\rangle\) thus preserves anisotropy at each step.
Starting with \(q\) gives a contradiction. This proves \textup{(ii)}
by Lemma~\ref{l:dim}.
\end{proof}

In particular, over a number field a smooth projective geometrically integral curve of genus at least two without a rational point has all three invariants equal to one. Its canonical bundle is ample, and a zero-dimensional image of a rational self-map would give a rational point by geometric integrality.

\section{Root tests with a single integer input}\label{sec:ar}

A marked point will supply one integer, an affine integral form in a tuple of unknown integers. Multiplication requires some care under this restriction. We use the polynomials
\[
 F_0(A,Z)=Z^6+Z-A,\qquad
 F_1(A,Z)=(27A-Z^3-18Z)^2-27Z^2+243 .
\]
Write \(R_i(A)\) for solubility of \(F_i(A,Z)=0\) in \(L\in\mathcal L\).

\begin{lemma}\label{l:sextic}
For \(A\in\Z\) the two conditions are respectively
\[
 \begin{array}{ll}
 R_0(A):& A=x^6+x,\quad x\in\Z,\\
 R_1(A):& A=u^3+2u+v,\quad u^2-3v^2=1,\quad u,v\in\Z .
 \end{array}
\]
\end{lemma}
\begin{proof}
The degree of a root in \(L\) is at most six and divides \([L:\Q]\). Its possible values are \(1,2,4,5\). In the last two cases the complementary factor supplies a root of degree at most two, possibly outside \(L\). We show that all roots of degree at most two are rational and yield the stated representations.

For \(F_0\), subtract the equations of two quadratic conjugates and divide by their difference. With integral trace \(t\) and nonzero integral norm \(m\) this gives \(t(t^2-m)(t^2-3m)=-1\), impossible since then \(|t|=1\) and \(|1-3m|\ge2\). Rational roots are integral.

For \(F_1\), put \(u=Z/3\), \(v=A-u^3-2u\), giving \(u^2-3v^2=1\). A negative finite valuation of \(u\) would give \(w(v)=3w(u)\), whence \(4w(u)=-w(3)\). With value group \(\Z\), the left side is a negative multiple of four while \(w(3)\) is \(0,1\) or \(2\). Thus \(u,v\) are integral. If \(A=0\), then \(u^2\) solves \(3X(X+2)^2-X+1=0\), an irreducible cubic by the rational root test. Changing both signs now allows \(A>0\).

In the real quadratic case \(u,u'\ge1\) for both conjugates since \(|v|<|u|/\sqrt3\). We would have
\[
 (u^2+uu'+u'^2+2)|u-u'|=|v-v'|<(u+u')/\sqrt3 ,
\]
whereas \(|u-u'|\ge1\) by integrality of the discriminant. In the imaginary quadratic case write \(u=x+iy\), so \(|y|\ge1/2\). One of \(\sqrt3v\pm u\) has modulus at most one since their product is \(-1\). Hence \(|\operatorname{Im}(v)/y|\le\sqrt3\), and taking imaginary parts gives \(y^2=3x^2+2+\operatorname{Im}(v)/y>3x^2\). The case \(x=0\) forces \(v\) purely imaginary and contradicts \(A>0\). With \(t=2x,\ m=x^2+y^2\) we have \(0<t^2<m\), so
\[
  m^2<(m+1)^2-t^2=(3v\bar v)^2<(m+1)^2 .
\]
This excludes an integer square. The converse uses \(Z=x\) and \(Z=3u\), respectively.
\end{proof}

The degree restriction in Lemma~\ref{l:sextic} is substantive. The integer \(1\) is never \(x^6+x\) by parity. Yet \(F_0(1,Z)\) has a root in an extension of degree six. Its reduction \(Z^6+Z+1\) modulo two has no linear factor and is divisible by none of \(Z^2+Z+1,\ Z^3+Z+1,\ Z^3+Z^2+1\), proving irreducibility.

\begin{lemma}\label{l:unary}
Every c.e.\ relation on integer tuples is given, uniformly for \(L\in\mathcal L\), by existential integer variables and a finite conjunction of affine integral equations and conditions \(R_i\) on affine integral forms. True tests admit integer roots.
\end{lemma}
\begin{proof}
By Waring's theorem \cite[\S1.1]{Vaughan} every nonnegative integer is a sum of \(r\) sixth powers for some fixed \(r\). Since \(x^6+x\ge0\), we can define \(a\ge0\) by writing \(2a\) as a sum of \(2r\) outputs of \(R_0\), using opposite roots in pairs.

\hd{An arbitrarily large scale}
Impose
\[
 T\ge100,\qquad B\ge100T,\qquad R_1(B-T),\quad R_1(B+T).
\]
Choose integer Pell witnesses for both tests by Lemma~\ref{l:sextic}. A positive output \(u^3+2u+v\) forces \(u>0\) and lies in \([u^3,4u^3]\). Since \((B+T)/(B-T)\le101/99\), the larger \(u\) divided by the smaller is at most \((4\cdot101/99)^{1/3}<2\). Distinct positive first coordinates of Pell solutions have ratio at least two. Indeed the quotient of the larger unit \(u+\sqrt3|v|\) by the smaller has integral coefficients, with rational part at least two and positive irrational part. Multiplication gives the bound. Thus the two outputs have the same \(u\) and opposite \(v\), so
\[
 T=|v|,\qquad B=u^3+2u,\qquad T^3<B<10T^3 .
\]
Powers of \(2+\sqrt3\) supply arbitrarily large such scales.

\hd{Sixth powers}
Given \(X\in\Z\), also require \(T\ge12|X|\) by two affine inequalities. For \(0\le h\le6\) put \(W_h=T+hX\), so \(T/2\le W_h\le3T/2\). Require
\[
 A_h\ge B,\qquad R_0(A_h-W_h),\qquad R_0(A_h+W_h).
\]
Choose integer roots \(x_-,x_+\) by Lemma~\ref{l:sextic} and set \(m=\max(|x_-|,|x_+|)\). Then \(2m^6\ge A_h>T^3\), so \(m>\sqrt T/2\). Unequal magnitudes would force the output gap to be at least
\[
 m^6-(m-1)^6-2m\ \ge\ m^5/2\ >\ T^{5/2}/64\ >\ 3T\ \ge\ 2W_h.
\]
The two outputs differ, so the roots are opposite. Subtracting the outputs gives \(x_+=W_h\), and averaging gives \(A_h=W_h^6\). Conversely these values work since \((T/2)^6>10T^3\). Now
\[
 \sum_{h=0}^6(-1)^h\binom6h A_h=720X^6,\qquad
 \sum_{i=0}^4(-1)^i\binom4i(X-2+i)^6=360X^2+120 .
\]
Equating the first sum to \(720Y\) defines \(Y=X^6\). Using these sixth powers and equating the second sum to \(360Z+120\) defines \(Z=X^2\). Finally \(2XY=(X+Y)^2-X^2-Y^2\) gives multiplication. The Davis--Putnam--Robinson--Matiyasevich theorem \cite{Jones} finishes the proof, representing signed inputs by differences of nonnegative integers.
\end{proof}

Apply the lemma to \(\{(e,\boldsymbol c):e\in\N,\ \boldsymbol c\in\W_e\}\). Append the equality \(e=s\) and the root tests \(G_i(c_i,Z)=0\). The system now has a single integer vector \(\boldsymbol u\in\Z^h\) including \(e,\boldsymbol c\), affine equalities, and monic tests of bounded degree with one affine reading apiece. It expresses \eqref{eq:rule} also for \(s\in\Q\setminus\N\), since no admissible index \(e\) equals such an \(s\). Each successful monic test has a root in the ring of integers of \(L\).

\section{The two auxiliary fields}\label{sec:base}

The construction proceeds in the order \(T\leftarrow B\leftarrow C\). A cubic \(T\) controls the index and the local behavior of a Severi--Brauer surface \(P_*\). The curve \(B\) provides independent cubic residue fields. After constructing \(C\) in Section~\ref{sec:curve}, we will choose a product \(R\) depending on \(C\) by Lemma~\ref{l:aux}. The fields \(L(C\times P_*)\) and \(L(C\times R)\) will force incompatible conditions on a putative compression.

\subsection{A cubic and a Brauer class}

Set \(b_0=5\cdot13\cdot17\) and take
\[
 T:\ X^3+b_0Y^3+b_0^2Z^3=0 .
\]
Let \(\beta\in\Br(\Q)\) have invariants \(1/3\) at \(17\), \(-1/3\) at \(5\) and zero elsewhere. This class has index three by the global invariant theorem and period--index equality \cite{GS}. Let \(P_*\) be the associated Severi--Brauer surface. For a smooth projective geometrically integral \(V/\Q\) put \(H_V=\ker(\Br(\Q)\to\Br(\Q(V)))\).

\begin{lemma}\label{l:base}
Every element of \(H_T\) vanishes at \(17\). If \(K\) is a number field or an extension of any completion of \(\Q\), then \(T(K)\ne\varnothing\) implies \(P_*(K)\ne\varnothing\).
\end{lemma}
\begin{proof}
At \(p=5,17\) the nonzero terms of the cubic have distinct valuations modulo three over a finite extension of \(\Q_p\) of ramification index prime to three. Thus a point forces the ramification index to be a multiple of three. The point \([-\sqrt[3]{b_0}:1:0]\) gives index three locally and globally. Over a number field carrying a point the local invariants of \(\beta\) all vanish. For arbitrary extensions of \(\Q_p\) at the two exceptional primes, the Roquette--Lichtenbaum theorem \cite[Theorem~3]{Lichtenbaum} gives a kernel of order three for \(\Br(\Q_p)\to\Br(\Q_p(T))\). This kernel contains \(\beta_{\Q_p}\) since \(\Br(\Q_p)\simeq\Q/\Z\). The class therefore vanishes on \(T_{\Q_p}\) by injectivity into the Brauer group of the function field \cite[Proposition~6.6.7(i)]{Poonen}. Pull back along the given point. At the other places \(\beta\) already splits.

To control the \emph{global} kernel, the Jacobian of \(T\) is
\(J:y^2=x^3-432\). Indeed, scaling the last two coordinates by a cube root of \(b_0\) and its square identifies \(T\) geometrically with the Fermat cubic. The descent discrepancy \(\operatorname{diag}(1,\zeta,\zeta^2)\) for \(\zeta^3=1\) fixes the residue differential, hence acts trivially on the Jacobian. The model follows from \(x=12/(u+v),\ y=36(u-v)/(u+v)\) on \(u^3+v^3=1\). Fermat's theorem for exponent three \cite{Fermat} gives exactly three rational points, with \((12,36)\) generating \(J(\Q)\).

By the Picard--Brauer sequence and injectivity for the function field of a smooth variety \cite[Corollary~6.7.8 and Proposition~6.6.7(i)]{Poonen}, \(H_T\) is the obstruction image of invariant geometric line bundle classes. Their degrees are \(3\Z\), since the hyperplane has degree three and \(\Pic^1_{T/\Q}\simeq T\) has no point. The hyperplane descends. For the remaining generator the group law modulo \(17\) gives
\[
 [2](5,4)=(16,14),\qquad [3](5,4)=(12,2)\equiv(12,36).
\]
Good reduction and \'etaleness of multiplication by three give divisibility by three in \(J(\Q_{17})\). The local obstruction image is killed by three by restriction to the cubic point and corestriction. Functoriality now proves the first assertion.
\end{proof}

\begin{lemma}\label{l:descent}
For any \(t\ge1\) there is a smooth projective geometrically integral curve \(B\) of genus at least two with a degree-four map to \(T\), at least four distinct rational automorphisms and cubic points \(q_1,\ldots,q_t\) with residue fields \(K_i\) whose compositum has degree \(3^t\). For \(L\in\mathcal L\) any nonzero polynomial over \(L\) of degree less than \(3t\) with a root in every \(LK_i\) has a root in \(L\).
\end{lemma}
\begin{proof}
Project \(T\) from a rational point of the plane off \(T\) to get a degree-three map to \(\PP^1\). Given a preceding compositum \(K\), apply Hilbert irreducibility \cite{SerreTopics} to the integral cover \(T_K\to T\to\PP^1\) over \(\Q\). A full-degree fiber supplies a new cubic field linearly disjoint from \(K\). Choose distinct fibers successively. On \(T\) take two double covers given by square roots of sections of the square of a sufficiently ample line bundle. Prescribe a nonzero square at each selected point in local trivializations and choose the zero divisors simple, nonempty and disjoint by interpolation and Bertini. The fiber product is smooth and geometrically integral since each cover branches where the other is unramified. It has the four deck transformations and the desired cubic points. Riemann--Hurwitz gives the genus bound.

Coprimality preserves the compositum degree after adjoining \(L\). In the absence of an \(L\)-root, a root in each \(LK_i\) must generate that cubic extension. Two of these roots with the same minimal polynomial would put a degree-nine compositum inside a splitting field of degree at most six. Thus the polynomial has at least \(t\) distinct irreducible cubic factors, a contradiction.
\end{proof}

\subsection{Products with no compression}

\begin{lemma}\label{l:aux}
Let \(n\ge12\), and let \(C/\Q\) be a smooth projective geometrically integral curve with a cubic point and a map to \(B\) of degree prime to three. For \(d=n-2\) one can choose a product \(R\) of \(d\) smooth projective genus-one curves over \(\Q\) such that, for every \(L\in\mathcal L\),
\[
  P_*(L(C\times R))=\varnothing,\qquad
  R(L(C\times P_*))=\varnothing,\qquad
  \cdim((C\times R)_L)=n-1 .
\]
\end{lemma}
\begin{proof}
The curve \(C\) has index three and genus at least two. Use the cubics
\[
 U_a:\quad X^3+103Y^3+103^2 Z^3-3a\cdot103XYZ=0,\qquad a=1+\ell,
\]
for successively chosen primes \(\ell>3\), different from \(103\). They are smooth, with a cubic point at \(Z=0\) and a \(17\)-adic point since \(103\equiv1\bmod17\). At \(103\), over a finite extension with ramification index prime to three, the pure terms have distinct valuations modulo three whenever nonzero. If all are nonzero the mixed term has valuation at least their average, strictly above the minimum. Otherwise the mixed term vanishes. There is no point in either case. In particular \(U_a(L)\) is empty, since some local degree at \(103\) is prime to three.

Over \(\ol\Q\) scaling gives \(x^3+y^3+z^3-3axyz=0\). On \(x+y+az=1\) this becomes
\[
 3(x-y)^2=4(a^3-1)z^3-9a^2z^2+6az-1.
\]
For clarity, put \(A=4(a^3-1)/3\). With \(X'=Az\) and \(Y'=A(x-y)\) we obtain
\[
 (Y')^2=(X')^3-3a^2(X')^2+2aA X'-A^2/3.
\]
This equation has \(c_4=16a(a^3+8)\) and discriminant \(2^{12}(a^3-1)^3/27\), giving \(j=27a^3(a^3+8)^3/(a^3-1)^3\). At \(\ell>3\) the numerator is a unit and \(a^3-1=\ell(3+3\ell+\ell^2)\) has valuation one. Choose \(\ell\) successively at primes of good reduction for \(\Jac(C)\) and all previously chosen Jacobians. The new elliptic curve has \(j\)-valuation \(-3\), so it cannot be a geometric isogeny factor of any of these by the criterion for potential good reduction \cite{Silverman,ST}. Take \(R\) to be the product of the resulting \(d\) cubics.

Over \(\ol\Q\) the Picard group of \(C\times R\) is the direct sum of the Picard groups of its factors via pullback. To see this, successively adjoin a curve factor. A line bundle trivialized on both coordinate slices through chosen geometric base points determines a homomorphism from the Albanese of the first product to the Jacobian of the new factor. All these homomorphisms vanish. The remaining pullback decomposition is canonical and Galois equivariant. Taking invariants and using functoriality of the Picard--Brauer obstruction gives
\[
 H_{C\times R}=H_C+\sum_a H_{U_a}.
\]
Each \(H_{U_a}\) vanishes at \(17\) by local solubility. For \(\alpha\in H_C\) the cubic point gives \(3\alpha=0\). Corestriction along \(C\to T\) gives \(\deg(C/T)\alpha\in H_T\). This degree is prime to three, so Lemma~\ref{l:base} proves vanishing of \(\alpha\) at \(17\). Thus \(\beta\) survives over \(\Q(C\times R)\). It also survives over \(L(C\times R)\), since corestriction would otherwise kill \([L:\Q]\beta\) over \(\Q(C\times R)\). Both kernel computations have been made over \(\Q\) before extending the constants.

Geometrically, rational maps to a genus-one curve from a smooth product extend and, after choosing origins and base points, factor through its Albanese variety up to translation \cite{MilneAbelian}. A rational factor in the source contributes nothing, as is also seen by restricting to lines. Hence a map from \(C\times P_*\) to any \(U_a\) over \(L\) would give a constant \(L\)-point. In a self-map of \(C\times R\) each genus-one component depends only on its own factor. The component to \(C\) factors through \(C\) by Riemann--Hurwitz on each genus-one factor. These factorizations descend by uniqueness. No component can be constant since none of the factors has an \(L\)-point. Every such self-map is therefore dominant.
\end{proof}

\section{One elliptic coordinate for all the integers}\label{sec:curve}

We first arrange that \emph{every} map from a curve to an elliptic curve gives an integer vector, up to translation. The same vector will enter all the tests, even those taken at different cubic points. Prescribing the differentials gives the linear forms in that vector.

\begin{lemma}\label{l:jets}
Fix \(h\ge1\). Let \(B\) and its cubic points \(q_i\), of residue fields \(K_i\), be as in Lemma~\ref{l:descent}. Assign to each member \(j\) of a nonempty finite list a vector \(v_j\in\Z^h\) and an index \(i(j)\in\{1,\ldots,t\}\). Repetitions are allowed. There exist a smooth projective geometrically integral curve \(C/\Q\), a map \(\pi_B:C\to B\) of degree prime to three, a non-CM elliptic curve \(E/\Q\), maps \(\psi_1,\ldots,\psi_h:C\to E\), and \(x\in\Q(C)\) with the following properties.
\begin{enumerate}
\item There are distinct closed points \(m_j\) above \(q_{i(j)}\) with the same residue fields as their images. For distinct integers \(a_j\), the functions \(\tau_j=x-a_j\) are parameters at \(m_j\). With \(r_E\in\Q(E)\) a fixed local parameter at the origin \(O\) of \(E\),
\[
 \psi_l(m_j)=O,\qquad r_E(\psi_l)\equiv(v_j)_l\tau_j\pmod{\tau_j^2}.
\]
\item For every field \(M/\Q\), each morphism \(C_M\to E_M\) has a unique expression
\begin{equation}\label{eq:allmaps}
            P+\sum_{l=1}^h [u_l]\psi_l,
       \qquad P\in E(M),\qquad \boldsymbol u\in\Z^h .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose \(E\) with rational \(j\)-invariant of negative valuation at a good prime for \(\Jac(B)\). A CM \(j\)-invariant would be integral. This choice also excludes any nonzero geometric homomorphism between \(E\) and \(\Jac(B)\) in either direction. Indeed, such a homomorphism would make \(E\) an isogeny factor after a finite extension and hence give potentially good reduction, contrary to the criterion in \cite[Proposition~VII.5.5]{Silverman}.

\hd{Directions and degrees}
On \(B\times E^h\times\PP^1\), with last coordinate \(x\), blow up the points \((q_{i(j)},O,\ldots,O,a_j)\). On each exceptional divisor mark the point of direction \((0,v_j,1)\) in the tangent coordinates from the factors, using \(r_E\) on each copy of \(E\). These directions are defined over the indicated cubic fields. We will cut the blowup by \(h+1\) ample divisors, all passing through these marks.

For cut \(l\) take a high power, divisible by three, of a fixed very ample bundle, tensored with the pullback of a degree-one bundle from factor \(l\) of \(E^h\times\PP^1\). Take the fixed bundle to be an external product pulled back and twisted down by the exceptional divisors, with the external degrees sufficiently large. Over the generic point of \(B\), the blowup has no effect. If \(D_{li}\) is the degree of the \(l\)-th bundle in the \(i\)-th factor of \(E^h\times\PP^1\), the intersection number is
\[
 \sum_{\sigma\in S_{h+1}}\prod_{l=1}^{h+1}D_{l,\sigma(l)}
 \equiv 1 \pmod 3 .
\]
Indeed a repeated factor gives zero in the intersection product, and \(D_{li}\equiv\delta_{li}\pmod3\). The intersection number is positive and prime to three, regardless of how large we take the powers.

The first \(h\) cuts give a smooth surface \(S\) transverse to the exceptional divisors at the marks. Use Bertini off the marks and independent first jets at them. All successive smooth ample sections are geometrically connected. Blowup invariance and integral weak Lefschetz down to dimension two \cite{Voisin} give, by the projections,
\[
     \Pic^0(S_{\ol\Q})\simeq \Jac(B)_{\ol\Q}\times(E^\vee_{\ol\Q})^h .
\]
The assertion is integral. Over \(\C\) the sections induce isomorphisms on first integral homology and on the Hodge structures of the free parts. Thus the pullback above is an isomorphism of abelian varieties, with no finite-index ambiguity.

\hd{The last cut}
Take a general pencil on \(S\) in the last indicated bundle through the marks, choosing its power after \(S\) is fixed. Two general generators have independent linear terms at every base point. At the marks this follows from jet separation, and elsewhere from Bertini applied first to one generator and then to its intersection with the other. The base is finite and reduced, and all members are smooth there. A general member is transverse at each mark to the corresponding exceptional curve on \(S\).

Away from the marks a singularity at a given point imposes three linear conditions. Degeneracy of its quadratic term imposes at least one more. These jets are independent of the imposed values at the marks by separation of subschemes of bounded length. Allowing two dimensions for the point leaves a bad locus of codimension at least two. A general pencil avoids its closure, so its geometric fibers are reduced with at worst nodes. The open conditions on the pencil can all be met over \(\Q\).

Blowing up the base gives a smooth projective surface \(S'\) fibered over the parameter line with geometrically connected fibers. Over \(\ol\Q\) there is a section from a base point. Write \(z\) for the parameter, \(J_\eta\) for the generic Jacobian and \(\Omega=\overline{\Q(z)}\). The restriction maps
\[
 \Hom_{\ol\Q}(E,\Pic^0(S'))\longrightarrow
 \Hom_{\ol\Q(z)}(E,J_\eta)\longrightarrow
 \Hom_{\Omega}(E,J_\eta)
\]
are isomorphisms by \cite[Theorems~4.4.1 and~4.5.2]{MB}. Apply these theorems with constant field \(\ol\Q\), base \(\PP^1_{\ol\Q}\) and the section just obtained. The generic curve is smooth and geometrically connected. For the second theorem every fiber is semistable, and we can distinguish a smooth fiber of multiplicity one. In the middle term \(\ol\Q(z)\) denotes the rational function field over \(\ol\Q\), whereas \(\Omega\) is algebraically closed.

\hd{The integral lattice}
We now return to the pencil over \(\Q\). Apply Moret-Bailly's version of Noot's specialization theorem \cite[Theorem~3.3(iii)]{MB} over the smooth open of the pencil over \(\Q\), to \(E\) and the relative Jacobian. On a Hilbert set of rational parameters the geometric Hom specialization is injective with finite cokernel. In characteristic zero this cokernel is torsion-free \cite[Proposition~3.1.1]{MB}, hence zero. Choose a smooth such member \(C\) transverse at the marks as above. Specialization of the displayed maps is restriction to \(C\) by \cite[diagram~(40)]{MB}. As \(\operatorname{End}_{\ol\Q}(E)=\Z\), dualizing shows that the projections induce an integral basis of \(\Hom_{\ol\Q}(\Jac(C),E)\). This basis persists under algebraically closed extension \cite[\S2.4.3(iii)]{MB}. Subtracting the resulting integer combination leaves a constant which descends to \(M\) by geometric integrality. No rational point on \(C\) is needed. The intersection number above is the degree of \(\pi_B\). On blowing down, transversality gives the prescribed tangent with last component nonzero, proving (i).
\end{proof}

\subsection{Assigning a point to each condition}

Fix the polynomials of Theorem~\ref{t:main}. Write \(D_0=\max(6,\max_i\deg_Z G_i)\) and use \(t=\lfloor D_0/3\rfloor+1\) in Lemma~\ref{l:descent}. Use the finite system from Lemma~\ref{l:unary} for the universal enumeration, together with the prescribed root tests. An affine reading \(b'+v\cdot\boldsymbol u\) uses a mark of direction \(v\). For an affine equality one mark suffices, placing its constant term on the other side, as in the equation \(e=s\). For each root test
\begin{equation}\label{eq:onetest}
                F(b'+v\cdot\boldsymbol u,\xi)=0
\end{equation}
use \(t\) marks, one over each \(q_i\). Here \(F\) is monic of positive degree at most \(D_0\) in the second variable. Choose the curve in Lemma~\ref{l:jets} with these assignments. It has genus at least two and index three by its map to \(B\) and its cubic points. For the chosen \(n\) take \(R\) from Lemma~\ref{l:aux}. All these choices precede the choice of an enumeration index \(s\) or a test field \(L\).

For a number field \(L\) with \(3\nmid[L:\Q]\), put
\begin{equation}\label{eq:tested}
 M=L,\ L(R)\ \text{or}\ L(P_*),\qquad K=M(C),\qquad M_j=MK_{i(j)}.
\end{equation}
The residue field of \(m_j\) on \(C_M\) is the field \(M_j\), by coprimality and regularity. Each \(Z\in E(K)\) gives a morphism \(C_M\to E_M\). Require \(Z\) to specialize to \(O\) at all marks. This sets \(P=O\) in \eqref{eq:allmaps}. By the linear term of the formal group law,
\[
            \left.\frac{r_E(Z)}{\tau_j}\right|_{m_j}=v_j\cdot\boldsymbol u.
\]
Thus the test at a mark uses only one variable \(Z\) on \(E\), and a single \(\xi\in\PP^1(K)\) can supply different roots at different marks.

\section{A projective hypersurface for the root condition}\label{sec:norm}

\begin{proposition}\label{p:norm}
Put \(G=E\times\PP^1\times\PP^9\). There are hypersurfaces \(H_s\subset G_{\Q(C)}\), each cut out by a nonzero multihomogeneous equation \(F_s=0\) of fixed multidegree with coefficients polynomial in \(s\), such that for every \(s\in\Q\) and every choice in \eqref{eq:tested},
\[
 H_s(M(C))\ne\varnothing
 \quad\Longleftrightarrow\quad
 \text{the root condition \eqref{eq:rule} holds for }\W_s\text{ over }L.
\]
We use the plane embedding of \(E\) together with the graph of \(r_E:E\to\PP^1\).
\end{proposition}

An elliptic point chooses the integer vector and the first projective line records the roots. The last factor compactifies a norm equation in nine variables. For necessity the equation must force the correct specializations over \emph{all three} fields in \eqref{eq:tested}. For sufficiency it is enough to solve the equation over \(L(C)\). We use the local-to-global principle only for this last field.

\subsection{Local choices and projective coordinates}

Choose a positive integer \(a_0\) prime to three, sufficiently large that a function \(P_0\in\Q(C)\) exists with polar divisor exactly \(a_0\sum_j m_j\). This follows from Riemann--Roch by avoiding finitely many proper linear subspaces. Fix a positive integer \(N\) with \(3N>a_0\). Let \(\lambda_j(x)\) denote the Lagrange polynomials taking value \(\delta_{ij}\) at \(a_i\).

Choose two distinct large primes \(r_1,r_2\equiv1\pmod3\), split completely in a common finite Galois extension containing all \(K_i\), the cube roots of unity and fields defining points of \(R,P_*\). By Chebotarev \cite{Neukirch} we can impose the following good reduction conditions. The curves \(C,E\) have smooth proper models with geometrically integral special fibers. The geometric marks extend to disjoint sections, \(\tau_j\) are parameters along them, and the \(a_j\) are distinct modulo the primes. The functions \(x,r_E\) and maps \(\psi_l\) have good models near the sections and origin as appropriate. The divisor of poles of \(P_0\) extends without extra poles, and \(P_0\) has vertical order zero. These conditions exclude only finitely many primes, independently of \(s,L\) and the witnesses.

Let \(\Delta/\Q\) be the central division algebra of degree three with local invariants \(1/3,-1/3\) at \(r_1,r_2\) and zero elsewhere, by the invariant theorem and period-index equality \cite{GS}. This algebra is distinct from the one defining \(P_*\). By the Chinese remainder theorem choose an integer \(A\) reducing to a nonzero noncube at both primes.

\begin{lemma}\label{l:block}
Over all \(M_j\) and \(K\) of \eqref{eq:tested}, \(\Delta\) stays division and \(X^3-A\) is irreducible. For every \(m\ge1\) there is a homogeneous integral form \(B_m\) of degree \(b_m\) a power of three in \(m\) coordinates, vanishing only at the zero vector over those fields. This last property also holds over extensions of \(\F_{r_i}\) of degree prime to three.
\end{lemma}
\begin{proof}
For either prime \(r_i\), choose a completion \(L_v\) above it of degree prime to three over \(\Q_{r_i}\), using the sum of the local degrees. Each \(LK_\nu\), \(1\le\nu\le t\), embeds over \(L\) into \(L_v\) by complete splitting. The invariant of \(\Delta\) remains nonzero in \(L_v\). The cubic \(X^3-A\) remains irreducible even over its residue field, whose degree over \(\F_{r_i}\) is prime to three.

The extensions from \(LK_\nu\) to the function fields of \(R\) and \(P_*\) are regular, so neither adds a cube root of \(A\). Splitting \(\Delta\) in either function field would give a rational map to the Severi--Brauer variety of \(\Delta\). Both sources have \(L_v\)-points and are smooth, so Lang--Nishimura would give a splitting over \(L_v\). This proves the assertions over each marked residue field \(M_j\).

A root of \(X^3-A\) over \(K\) would be integral at a mark and reduce to a root there. In a fixed rational basis of \(\Delta\), every nonzero vector \(z\) over \(K\) satisfies
\begin{equation}\label{eq:minord}
 \operatorname{ord}_{m_j}\Nrd(z)=3\min_l\operatorname{ord}_{m_j}z_l.
\end{equation}
Indeed, divide by the minimum power of a parameter and use the anisotropic residual norm. This proves division over \(K\).

Start with \(B_1(X)=X\), recursively apply \(B_{2m}(X,Y)=B_m(X)^3-A B_m(Y)^3\) on two equal blocks for \(m\) a power of two, and pad shorter inputs by zeros to the next power of two. The stated properties follow by induction.
\end{proof}

For any multihomogeneous polynomial \(Q\) of degrees \(e_l\) on projective blocks \(Y_l\) of lengths \(m_l\), set
\begin{equation}\label{eq:blocks}
[Q]=\frac{Q^{b^\ast}}{\prod_l B_{m_l}(Y_l)^{b^\ast e_l/b_{m_l}}},\qquad b^\ast=\max_l b_{m_l}.
\end{equation}
This is a scalar since all degrees in the quotient cancel. With integral coefficients and primitive blocks at a valuation where the residual forms are anisotropic, the denominator is a unit. Thus reduction gives the same normalized test. A list of equations is imposed by applying another \(B_m\) to the list of normalized scalars.

\subsection{The equation and its necessary conditions}

Use coordinates \((Z,\xi,[z:u])\) on \(G\), where \(z\) has nine coordinates. Write \(r_E(Z)=[\rho_0:\rho_1]\). For a mark \(m_j\), use the reading \([V:W]=[\rho_0:\tau_j\rho_1]\). Since \(\tau_j\) is nonzero in \(\Q(C)\), this defines a morphism to \(\PP^1\) over \(\Q(C)\), including at poles of \(r_E\).

At each mark require \(Z=O\) in the plane model. Append the assigned affine equality or root equation. For example, \(e=s\) uses \(V-sW\) at the mark reading \(e\). For \eqref{eq:onetest}, write \(\xi=[X_0:X_1]\), \(a_F=\deg_A F\), \(d_F=\deg_Z F\), and use the polynomial
\[
 W^{a_F} X_1^{d_F}\,F\bigl(b'+V/W,X_0/X_1\bigr).
\]
At \(X_1=0\) its restriction is \(W^{a_F}X_0^{d_F}\) by monicity. Thus it cannot vanish at an infinite root once the reading is finite.

Normalize each of the equations at \(m_j\) by \eqref{eq:blocks}. Apply the form of Lemma~\ref{l:block} in the corresponding number of variables to the resulting scalars and call its value \(h_j\). Set
\begin{equation}\label{eq:normvalue}
 H=\sum_j\lambda_j(x)h_j,\qquad
 c=(r_1r_2)^{-1},\qquad f=1+P_0H^{3N}+cH^{6N}.
\end{equation}
On \(E\times\PP^1\) over \(\Q(C)\), write \(H=T_s/D_H\) using products of powers of the block forms as a common denominator. The two sections have the same multidegree. The parameter enters only the numerator, and \(D_H\) never vanishes at a \(K\)-point by Lemma~\ref{l:block}. Take
\begin{equation}\label{eq:surfaceF}
 F_s=D_H^{6N}\Nrd(z)-u^3\big(D_H^{6N}+P_0T_s^{3N}D_H^{3N}+cT_s^{6N}\big).
\end{equation}
The norm term makes this section nonzero for every \(s\). Components introduced by clearing denominators cannot contribute \(K\)-points.

For any \((Z,\xi)\) over \(K\), every \(h_i\) is integral at every mark. Scale the projective reading to primitive coordinates \emph{before} reduction, even if both displayed entries initially reduce to zero. The residue of \(H\) at \(m_j\) is that of \(h_j\) by interpolation. At a zero of \(F_s\) over \(K\), anisotropy excludes \(u=0\), so \(f=\Nrd(z/u)\). If \(H\) were a unit at a mark, \(f\) would have order \(-a_0\) there, contradicting \eqref{eq:minord}. Thus \(H\) vanishes at every mark. Since \(3N>a_0\), the value of \(f\) there is one.

It follows first that \(Z\) specializes to \(O\) at every mark. The readings at their own marks are consequently finite and give the prescribed linear forms of one integer vector. Monicity then excludes an infinite value of \(\xi\) at a root test. For each such test the specialized polynomial has roots in every \(MK_i\). These roots lie in \(LK_i\) by regularity, and Lemma~\ref{l:descent} gives a root in \(L\) since \(3t>D_0\). The affine equalities include \(e=s\), and the integer tests force a valid enumeration index and a listed tuple by Lemma~\ref{l:unary}. This proves necessity in Proposition~\ref{p:norm}.

\subsection{A reduced norm over the number field of constants}

\begin{lemma}\label{l:normlocal}
Let \(f\in L(C)^\times\). For every finite place \(v\) of \(L\) at which \(\Delta\) does not split, take a regular proper model \(\mathcal C\) of \(C_{L_v}\) over the valuation ring. If \(f\) is a reduced norm over every completion at a codimension-one point of each such model, then \(f\) is a reduced norm over \(L(C)\).
\end{lemma}
\begin{proof}
By Kummer theory the class of \(\Delta_{L(C)}\) lies in \(H^2(L(C),\mu_3)\). The reduced norm criterion for prime degree \cite[Theorem~12.2]{MS} says that \(f\) is a reduced norm precisely when the following class vanishes.
\[
 \alpha=[\Delta_{L(C)}]\cup(f)\in H^3(L(C),\mu_3^{\otimes2}).
\]
At the stated places the residue characteristic differs from three. The Kato complex \cite{Kato} for this regular integral surface over a henselian discrete valuation ring with finite residue field gives an injection
\[
 H^3(L_v(C),\mu_3^{\otimes2})\longrightarrow
 \bigoplus_{y\in\mathcal C^{(1)}} H^2(\kappa(y),\mu_3).
\]
Indeed, the kernel is the degree-two Kato homology, zero by \cite[(8.1) and Theorem~8.1(2)]{KS} with coefficients \(\Z/3\Z\). Each residue factors through the corresponding completion. Thus \(\alpha\) vanishes over \(L_v(C)\) at these places. At all other places, including the archimedean ones, the algebra splits. The extension \(L(C)/L\) is regular of transcendence degree one. The global injectivity theorem \cite{Kato}, in the form of \cite[Conjecture~1 and Theorem~0.1]{Jan} with \(d=1\) and \(n=3\), now gives \(\alpha=0\) over \(L(C)\).
\end{proof}

\begin{proof}[Proof of sufficiency in Proposition~\ref{p:norm}]
Given a successful tuple, take the integer witnesses, set \(Z=\sum_l[u_l]\psi_l\), and let
\[
                        \xi=\sum_j\lambda_j(x)\xi_j ,
\]
where \(\xi_j\in L\) is a chosen root for a root test and zero otherwise. These values are algebraic integers by monicity. All marked equations now hold on reduction. Hence \(H\in L(C)\) vanishes at all marks and \(f\) has value one there. If \(H=0\) identically, use \(z=1\) in the algebra. Otherwise we apply Lemma~\ref{l:normlocal} with the smooth proper models at nonsplit places. Each such place lies over \(r=r_i\) with \(3\nmid[L_v:\Q_r]\).

\hd{Horizontal points}
The residue field \(J\) of a horizontal divisor is a finite extension of \(L_v\). If three divides \([J:L_v]\), the residual algebra splits and a point of its Severi--Brauer variety lifts over the completed ring by smoothness. Otherwise any value of order divisible by three is a norm. Indeed powers of a parameter with exponent a multiple of three are scalar norms, and every unit is a norm by surjectivity over the local field \(J\) \cite{Reiner} and Hensel lifting. Indeed the derivative of the norm in the direction of scalar multiplication is three times the nonzero norm value, which is nonzero in the characteristic-zero field \(J\). At a pole of \(f\) outside the marks the last summand in \eqref{eq:normvalue} dominates, so the order is divisible by three.

It remains to exclude a horizontal zero \(Q\in C(J)\) with \(3\nmid[J:\Q_r]\). There \(H(Q)\) is finite and nonzero. Write \(w(r)=1\) for the normalization on \(J\), \(w(0)=+\infty\), and \(z'=w(H(Q))\). The three values to compare are
\begin{equation}\label{eq:threevals}
             0,\qquad w(P_0(Q))+3Nz',\qquad -1+6Nz'.
\end{equation}
If the two outer values coincided, \(z'=1/(6N)\) would belong to \(e(J/\Q_r)^{-1}\Z\), contradicting \(3\nmid e(J/\Q_r)\). If \(w(P_0(Q))\ge0\), the middle value exceeds their average, so the minimum is unique.

If \(w(P_0(Q))<0\), then \(Q\) specializes to one of the marked sections, say above \(m_j\). In its formal disk,
\begin{equation}\label{eq:bounddisk}
 w(P_0(Q))\ge-a_0\,w(\tau_j(Q)),\qquad
 w(H(Q))\ge w(\tau_j(Q))>0.
\end{equation}
The first estimate follows from the polar divisor. For the second, the maps \(\psi_l\) send the section to the origin, so the expansions of \(r_E(\psi_l)\) lie in \(\tau_j\OO_J[[\tau_j]]\), where \(\OO_J\) is the valuation ring of \(J\). The integral formal group law gives the same property for \(r_E(Z)\) for any integer vector. In this disk use the primitive readings
\[
 [r_E(Z)/\tau_j:1]\quad\text{at the assigned mark},\qquad
 [r_E(Z):\tau_i]\quad\text{for }i\ne j.
\]
Indeed \(\tau_i=\tau_j+a_j-a_i\) is a unit for \(i\ne j\). Interpolation of \(\xi\) is integral, as are the coefficients of the tests, including the successful index \(s\). The normalizing forms are units on primitive coordinates at the center by Lemma~\ref{l:block} over the residue field of \(J\). Thus \(H\in\tau_j\OO_J[[\tau_j]]\), proving \eqref{eq:bounddisk} uniformly in the witnesses. The middle value in \eqref{eq:threevals} is positive by \(3N>a_0\). Once again the minimum is unique, excluding a zero.

\hd{The vertical divisor}
The special fiber is geometrically integral. At its generic point the valuation normalized by \(w(r)=1\) has value group \(e(L_v/\Q_r)^{-1}\Z\), and \(w(P_0)=0\). The same comparison as in \eqref{eq:threevals} gives a unique leading summand, either \(1\) or \(cH^{6N}\). Both are norms since \(c\) is a reduced norm over \(L_v\). The quotient of \(f\) by its leading summand is a principal unit, hence a cube by Hensel's lemma. This completes the local checks. Taking \(u=1\) in \eqref{eq:surfaceF} now gives a point over \(L(C)\), and therefore over all three fields in \eqref{eq:tested}.
\end{proof}

\section{A smooth family with four marked fibers}\label{sec:cut}

The hypersurface \(H_s\) may be singular at exactly the points needed for a section. An arbitrary resolution need not retain these points. We first place the hypersurface in a fiber over \(B\), where a prescribed derivative in the \(B\) direction gives a smooth ambient intersection. Three other fibers will give the two function-field tests and a zero-cycle of degree two on the generic fiber over \(C\).

Let \(C'\) be the smooth projective curve over \(C\) obtained by adjoining \(\sqrt{\tau_1}\), using Lemma~\ref{l:jets}. The simple zero makes this a geometrically integral double cover. Put \(d=n-2\ge10\). Recall that \(R\) is a product of \(d\) genus-one curves and \(P_*\) is a Severi--Brauer surface. We use the fields of \eqref{eq:tested},
\[
 K=M(C),\qquad M=L,\ L(R),\ L(P_*),\qquad 3\nmid[L:\Q],
\]
where \(L\) is a number field. In all three cases a point of \(C(K)\) comes from an automorphism of \(C_L\). Indeed, over an algebraic closure the auxiliary factors are products of curves of genus one or rational varieties. A rational map to a curve of genus at least two is constant along each such factor, by restriction to curves and Riemann--Hurwitz. Thus the map factors through \(C\), and the factorization descends to \(L\) by uniqueness. Since \(C(L)\) is empty, Riemann--Hurwitz gives the assertion. In the same way the points of \(B(K)\) come from nonconstant maps \(C_L\to B_L\).

\begin{proposition}\label{p:cut}
Over a nonempty open \(U\subseteq\A^1_\Q\) there is a smooth projective family of geometrically integral \(n\)-folds \(Y_s\) with morphisms
\[
 \pi:Y_s\to C,\qquad \eta:Y_s\to\PP^1,\qquad
 \rho:Y_s\to\PP^a,\qquad Y_s\to G
\]
for a sufficiently large \(a\). Fix disjoint embeddings of \(R,P_*\) into \(\PP^a\) as part of the construction. For each \(s\in U(\Q)\) the generic fiber of \(\pi\) is smooth and geometrically integral.
\begin{enumerate}
\item There are rational maps over \(C\) from \(C\times R,C\times P_*,C'\) to \(Y_s\) with respective \(\eta\)-values \(0,1,2\). On the first two maps \(\rho\) gives the indicated embeddings of the second factors.
\item For a point of \(Y_s(K)\), its projection to \(C\) is given by an automorphism \(\sigma\) of \(C_L\). Normalize the point by precomposing its rational map on the source with \(\sigma^{-1}\) on the \(C\)-factor, keeping \(M\) fixed. The projection is then the natural generic point. For this normalized point, \(\eta\in\{0,1,3\}\) and the following conditions hold.
\[
\begin{array}{c|ccc}
\eta & 0 & 1 & 3 \\ \hline
\text{necessary condition} & \rho\in R(K) & \rho\in P_*(K) & G\text{-coordinate in }H_s(K)
\end{array}
\]
The conditions at \(0,1\) also hold before normalization because they are defined over \(\Q\). Every point of \(H_s(K)\) lifts at \(\eta=3\) over the natural generic point.
\item The varieties \(Y_s\) admit generically finite surjective morphisms to \(\Gamma^n\), for a fixed smooth projective curve \(\Gamma/\Q\) of genus greater than \(g(C)\). In particular they are of general type and have maximal Albanese dimension.
\end{enumerate}
\end{proposition}

\subsection{Prescribing a hypersurface on finitely many fibers}

Set \(F=\Q(C)\). There are only finitely many nonconstant maps \(C_{\ol\Q}\to B_{\ol\Q}\). Indeed, their degrees are bounded by Riemann--Hurwitz, so their graphs lie in finitely many Hilbert schemes. The tangent space to the morphism scheme at such a map \(f\) is \(H^0(C_{\ol\Q},f^*T_B)=0\) by negative degree. Thus the nonconstant maps form a finite reduced scheme. Their values at the generic point give, by descent, a finite reduced subscheme \(J\subset B_F\). Four distinct \(F\)-points \(b_0,b_1,b_2,b_3\) arise from \(\pi_B\) and four specified automorphisms of \(B\). Fix a rational function on \(B_F\) regular on \(J\) with value \(i\) at \(b_i\) for \(0\le i\le3\) and value \(4\) on the remaining points, by Riemann--Roch. It defines a morphism \(B_F\to\PP^1_F\) and will give \(\eta\). Retaining that coordinate will separate the first two images even where their graphs over \(C\) meet.

Work over \(k=F(s)\) in the smooth projective variety
\[
       B_k\times G_k\times\PP^a_k,\qquad \dim G=11 .
\]
Embed \(R,P_*\) and \(\Spec F(\sqrt{\tau_1})\) in disjoint linear subspaces of the last factor over \(F\), using embeddings over \(\Q\) for the first two. Choose \(z_0\in\PP^a(\Q)\) outside the three subspaces and \(g_0\in G(\Q)\). Increase \(a\) so that
\[
       c=11+a-d\ge1,\qquad c-1\le a .
\]
The ambient dimension is \(12+a\), so \(c\) equations of the expected codimension will leave dimension \(d+1\) over \(k\). The inequality \(c-1\le a\) is equivalent to \(d\ge10\). Increasing \(a\) ensures room for the embeddings and \(c\ge1\).

We prescribe the first equation above \(J\). The table specifies its zero set on the fields \(K\) with the natural embedding of \(F\), after specialization of \(s\). The last column records how each row will be used.
\[
\begin{array}{@{}cccl@{}}
\toprule
 B & G & \PP^a & \text{Role}\\
\midrule
 b_0 & g_0 & R & \text{force image dimension at least }n-1\\
 b_1 & g_0 & P_* & \text{exclude an image of dimension }n-1\\
 b_2 & g_0 & \Spec F(\sqrt{\tau_1}) & \text{give a cycle of degree two}\\
 b_3 & H_s & z_0 & \text{lift a successful row}\\
\bottomrule
\end{array}
\]
Over every other point of \(J\) require a form with no zeros over these fields. The entry at \(b_2\) is impossible over \(K\) since \(\tau_1\) still has simple zeros on \(C_M\). Its role is to give a point after a quadratic extension.

Here are details of the interpolation. Use the projective blocks of \(G\) from Proposition~\ref{p:norm} and the last projective space. For each desired list of defining equations, raise each to the same power divisible by all the block degrees. Pad with powers of the forms of Lemma~\ref{l:block} to obtain a common multidegree. Apply another such form to the list of resulting sections. Its vanishing over a tested field is equivalent to all the equations, and it vanishes scheme-theoretically on the prescribed locus. For the empty zero set use a product of block forms. By further padding take the same arbitrarily large and divisible multidegree throughout the table. Each restriction is a nonzero section. In particular, on
\[
              \Sigma=\{b_3\}\times G_k\times\{z_0\}
\]
it is a nonzero scalar times a positive power of \(F_s\) times block factors nonvanishing on tested points. Here \(F_s\) defines \(H_s\), and the equations for \(z_0\) vanish on \(\Sigma\). The coefficient of a pure power in the combining form is nonzero by anisotropy. For the other three rows nonvanishing as a section follows already by testing a rational auxiliary coordinate outside the prescribed subspace.

At the four specified points prescribe also the derivative in a local parameter on \(B\), in a local trivialization, to be a product of block forms of this multidegree. By taking a sufficiently positive bundle on \(B\) we can interpolate these jets. This derivative is nonzero at all the relevant tested points. It is also nonzero at the generic points of the first three prescribed loci, denoted by \(S_0,S_1,S_2\). Their function fields are regular over \(\Q\), so the cubic polynomial used in the block forms stays irreducible. Take a general lift of these data as the first equation.

\subsection{The remaining cuts and the smooth locus}

For the other \(c-1\) equations prescribe vanishing on \(S_0,S_1,S_2\) and on the entire slice \(\Sigma\). Along \(\Sigma\) prescribe their differentials to be \(c-1\) independent coordinate differentials at \(z_0\) multiplied by a common product of block forms on \(G\). This uses precisely the inequality \(c-1\le a\). These are sections on the first infinitesimal neighborhood of \(\Sigma\) with zero value on \(\Sigma\). This neighborhood is disjoint from the first three loci. Serre vanishing extends the data for sufficiently large common powers of a very ample bundle, chosen with the required divisibility. At any point of \(\Sigma\) on the first hypersurface where the block factors are nonzero, the differentials of all \(c\) equations are independent by the nonzero derivative of the first equation in the \(B\) direction. This argument works even if \(H_s\) is nonreduced.

At the generic points of \(S_0,S_1,S_2\) the first differential is nonzero and the remaining ones can be chosen independent modulo it. Indeed the differences of lifts generate the twisted ideal sheaf there in high degree, and the three dimensions \(d,2,0\) are less than \(d+1\). Independence can be required at one smooth point of each geometric component simultaneously, since the choices lie in nonempty open subsets of an affine space over the infinite field \(k\).

\hd{The open away from \(J\)}
At each step the free sections give an immersion off the marked fibers. For the first cut, removing the imposed fibers with their multiplicities leaves a very ample bundle. For each later cut the differences of lifts are sections of a high twist of the ideal of the imposed subschemes. A lower twist generates that ideal, and multiplication by sections of a very ample bundle separates points and tangent directions away from its support.

Apply Bertini \cite{Stacks} to the linear span of one lift and these differences. If the data are nonzero, the affine system is the dense chart where the coefficient of the lift is normalized to one. For irreducibility take the projective closure of the immersed open over an algebraic closure. The hyperplane system there is base point free and the dimension before every cut is at least two. Two general hyperplanes cut in codimension two, and a third contains no component of that intersection. A general section is geometrically irreducible and meets the immersed open because the boundary has smaller dimension. Smoothness on the open gives geometric integrality there.

\hd{The fibers over \(J\)}
The first equation restricts to a nonzero section on each such fiber. Subsequent general equations cut properly away from the fixed loci. The fixed part on the first hypersurface has dimension at most
\[
 \max\{d,2,0,\dim G-1\}=d,
\]
since the first restriction to \(\Sigma\) is nonzero. The part outside the fixed loci has dimension at most \(11+a-c=d\). Hence no component of dimension \(d+1\) or more can be supported over \(J\).

Take the reduced closure of the intersection off the marked fibers. By the height theorem every component of the full intersection has dimension at least \(d+1\). Each component therefore meets the geometrically integral open off \(J\). Its reduced closure is the full reduced intersection and agrees with the original scheme near every smooth point just specified. Resolve projectively, preserving that smooth locus \cite{Hir}. The resulting variety over \(k\) receives the three generic maps in part~\textup{(i)} and a morphism from the open of \(H_s\) where the prescribed block factors are nonzero. For the latter assertion, the inclusion at \(b_3,z_0\) factors through the smooth locus by the independent differentials. This gives a lift on the whole open before any arithmetic solution has been chosen.

\subsection{A cover of general type and specialization}

Spread this smooth projective model over an open of \(C_{\Q(s)}\), retaining the projections and \(\eta\). Take a projective graph closure over the whole curve and resolve away from the smooth open. We obtain a smooth projective geometrically integral \(n\)-fold \(V/\Q(s)\) with the given generic fiber. The map to \(B\) on that fiber is dominant since it takes distinct marked values and the fiber is geometrically integral. In particular \(\eta\) is nonconstant there.

We now arrange general type while keeping the lifts. Embed \(V\) in a projective space with coordinates \(y\), and take a block form \(Q_0(y)\) of degree \(e\) from Lemma~\ref{l:block}. Use the linear system of rational functions
\[
       f=\eta(\eta-1)(\eta-2)(\eta-3)\frac{Q(y)}{Q_0(y)},
                     \qquad \deg Q=e .
\]
It vanishes at the three retained generic maps and on the open of the fourth locus where the lift is defined and \(Q_0\ne0\). The three generic maps have regular source fields over \(\Q\), so \(Q_0\) is nonzero there. The ratios of the functions recover the projective coordinates on a dense open. Hence the differentials of these functions span the cotangent space at the generic point over \(\Q(s)\), and also span the relative cotangent space over \(k\). Choose \(f_1,\ldots,f_n\) with independent differentials over \(\Q(s)\) and each with nonzero relative differential. Both are open conditions and rational coefficients suffice by density.

Let \(\Gamma\) be the smooth projective model of \(w^2=1+v^{2m+2}\) for an integer \(m>g(C)\), so its genus is \(m\). Form the cover
\[
                w_i^2=1+(\lambda_i f_i)^{2m+2},
                   \qquad \lambda_i\in\Q^\times .
\]
Choose the scalars successively so the right sides are independent modulo squares on the geometric generic fiber over \(C_{\Q(s)}\). On a dense smooth open of this fiber the preceding right sides are units and \(f_i\) is regular. Its image contains a nonempty open of the line over which the map is smooth and surjective, by generic smoothness and nonconstancy. For a fixed root \(v_0\) of \(1+v^{2m+2}\), put \(v_0/\lambda_i\) in this open by avoiding finitely many choices. The new right side has order one along a component of this level because \(v_0\) is a simple root. All preceding right sides have order zero there. This proves the asserted independence.

The cover is therefore geometrically integral also over the generic point of the first curve. It is split and \'etale along the required loci where the functions vanish. Close its graph over \(V\) retaining the maps to \(\Gamma^n\) and resolve isomorphically over the open of the \'etale cover. Choosing all signs positive lifts the three rational maps and the indicated open of \(H_s\). Independence of the differentials and finiteness of \(\Gamma\to\PP^1\) give a generically finite dominant morphism to \(\Gamma^n\).

\hd{Specialization of the maps}
Spread the projective family and its morphisms over a nonempty open \(U\) of the parameter line \cite{Spread}. Shrinking \(U\) gives smooth geometrically integral fibers. The morphism to \(\Gamma^n\) retains full differential rank on a nonempty open in each fiber, hence is surjective by properness. The ramification formula gives bigness of the canonical divisor. Composing with the product of the Abel--Jacobi embeddings gives maximal Albanese dimension.

The data defined over \(k=\Q(C)(s)\) spread over a nonempty open \(W\subset C\times U\). After shrinking \(U\), each \(W_s\) contains the generic point of \(C\). This preserves smoothness and geometric integrality of the generic fibers over \(C\), all incidence equations, the graph identity defining \(\eta\), and the three maps in \textup{(i)} on dense opens of their respective sources. For the last assertion, a nonempty open in each generic source spreads to an open meeting every remaining fiber after shrinking the base, by constructibility of its image.

The fourth lift requires more. First spread the lift to the embedded model \(V\) on the open of \(H_s\) where the prescribed block factors are nonzero. On that open the pullback of \(Q_0\) is defined. Spread the lift to \(Y_s\) on its nonvanishing locus. Both source opens are quasi-compact and of finite presentation. Thus the morphisms and their projection identities spread on the \emph{entire} indicated opens by shrinking \(W\) and then \(U\). No additional exclusion on an individual hypersurface is needed. At a tested \(K\)-point the block factors are nonzero. The first lift has projective coordinates over \(K\), so \(Q_0\) is nonzero there by Lemma~\ref{l:block}. The second lift is therefore defined.

Conversely, every normalized tested point projects to the generic point of \(C\). Its \(B\)-coordinate belongs to \(J\). The first equation and the graph identity for \(\eta\) still hold on the resolved model, including its exceptional divisors. The table now gives exactly the restrictions in \textup{(ii)}. This proves Proposition~\ref{p:cut}.\qed

\section{Compression and point data}\label{sec:proof}

We first record what the projection preserves over arbitrary ground fields. For a prime \(p\) we use canonical \(p\)-dimension \(\cdim_p\) in the sense of correspondences of multiplicity prime to \(p\) \cite{KarpenkoICM}. For a smooth projective geometrically integral \(X/K\), this is the minimum dimension of a closed subvariety of \(X\) carrying a zero-cycle of degree prime to \(p\) over \(K(X)\).

\begin{proposition}\label{p:inv}
For \(Y=Y_s\) as in Proposition~\ref{p:cut} and any field \(K/\Q\), \(Y_K\) and \(C_K\) have the same index and the same canonical \(p\)-dimension for each prime \(p\). For every finite discrete Galois module \(D\) over \(K\) and every \(i\ge0\),
\[
 \ker\big(H^i(K,D)\to H^i(K(Y),D)\big)
 =
 \ker\big(H^i(K,D)\to H^i(K(C),D)\big).
\]
\end{proposition}
\begin{proof}
Over \(F=K(C)\) the smooth projective generic fiber \(V\) of \(\pi_K\) has a zero-cycle of degree one. Indeed \(C'\) supplies a point over a quadratic extension, and there is a rational map \((P_*)_F\rat V\). A cubic splitting field over \(\Q\) for \(\beta\) exists by its index. After tensoring it with \(F\), Lang--Nishimura over each field factor gives a cycle of total degree three. Subtract the cycle of degree two.

The closure in \(Y_K\) of a closed point of \(V\) is an integral proper curve finite over \(C_K\), since it dominates \(C_K\) and has finite fibers. The map is flat since the base is regular of dimension one. Specializing the degree-one cycle over each closed point of \(C_K\) and pushing down to \(K\) proves \(\ind(Y_K)\mid\ind(C_K)\). The reverse follows from projection. The closures also give a correspondence of multiplicity one from \(C_K\) to \(Y_K\). Together with projection this gives \(p\)-equivalence for all \(p\), hence equality of canonical \(p\)-dimensions \cite[Lemma~3.3(b)]{KR}.

Finally \(H^i(F,D)\to H^i(F(V),D)\) is injective. At a closed point of \(V\) with residue field \(F'\), the completed local ring is a formal power series ring over \(F'\). A coefficient field compatible with \(F\) exists by separability of \(F'/F\) and Hensel's lemma. Thus \(F(V)\) embeds over \(F\) into an iterated Laurent series field over \(F'\).

For any field \(B_0\) of characteristic zero, restriction from \(B_0\) to \(B_0((t))\) is injective in Galois cohomology. Indeed the absolute Galois group map has a section acting on coefficients and fixing compatible roots of \(t\), by tame ramification \cite{SerreLocal148}. A class in the kernel therefore restricts to zero over every \(F'\). Corestriction kills the class over \(F\) after multiplication by each \([F':F]\). These degrees have gcd one by the cycle just constructed, proving the claim since \(F(V)=K(Y)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Use the family of Proposition~\ref{p:cut}. Its last assertion gives general type and maximal Albanese dimension. The projection to \(C\) gives one implication for points. Conversely, over a number field or an extension of a completion of \(\Q\), a \(C\)-point gives a \(T\)-point and hence a \(P_*\)-point by Lemma~\ref{l:base}. Apply Lang--Nishimura to \(C\times P_*\rat Y\). Over any algebraic extension of \(\Q\), a point on \(C\) descends to a number field. This proves all the point comparisons.

Fix \(L\in\mathcal L\). The index of \(C_L\) is three by coprimality (push a closed point down to \(\Q\) and use the cubic point for the opposite divisibility), hence so is the index of \(Y_L\) by Proposition~\ref{p:inv}. In particular a constant rational self-map of either variety is impossible.

\hd{A successful row}
Proposition~\ref{p:norm} supplies a point of \(H_s\) over \(L(C)\). Proposition~\ref{p:cut} lifts it to the generic fiber of \(\pi_L\). Properness over the smooth curve extends this point to a section. Composing with the projection gives a self-map with one-dimensional image. Moreover \(P_{Y_L}=P_{C_L}\), so Lemma~\ref{l:dim} and Theorem~\ref{t:depth} applied to the curve give all three values in \eqref{eq:profile}.

\hd{No successful row}
Set
\[
 F_R=L(C\times R),\qquad F_*=L(C\times P_*).
\]
Both fields give points of \(Y\). Proposition~\ref{p:norm} excludes the fourth marked locus over both. Lemma~\ref{l:aux} excludes the second locus over \(F_R\) and the first over \(F_*\). The third is already excluded by the double cover. Thus Proposition~\ref{p:cut} gives
\begin{equation}\label{eq:two}
 \begin{aligned}
 y\in Y(F_R)&\ \Longrightarrow\ \eta(y)=0,\quad \rho(y)\in R(F_R),\\
 y\in Y(F_*)&\ \Longrightarrow\ \eta(y)=1 .
 \end{aligned}
\end{equation}
These constraints are defined over \(\Q\), so they hold before normalization as well.

Suppose \(L\subseteq D\subseteq F_R\) and \(Y(D)\ne\varnothing\). The morphisms \(\pi,\rho\) give a \(D\)-point of \(C\times R\), since membership in the closed subscheme \(R\) can be tested over \(F_R\). By Lemmas~\ref{l:dim} and~\ref{l:aux} this forces
\(\trdeg_L D\ge n-1\). Indeed the point over \(D\) induces a self-map of \((C\times R)_L\) of image dimension at most \(\trdeg_L D\).

Let \(Z\subseteq Y_L\) be the reduced image closure of a rational self-map. Lang--Nishimura gives points on \(Z\) over both \(F_R\) and \(F_*\). The residue field of the image of the \(F_R\)-point has transcendence degree at least \(n-1\). If \(\dim Z<n\), this point therefore maps to the generic point of \(Z\). By \eqref{eq:two}, the entire integral variety \(Z\) lies in \(\eta^{-1}(0)\). Its \(F_*\)-point contradicts \eqref{eq:two}. Thus \(Y_L\) is incompressible. Theorem~\ref{t:depth} proves the remaining equalities. Since every list is admissible, this case always applies over \(\Q\).

\hd{Curves and unions}
A geometrically integral closed curve in \(Y_L\) cannot have constant image in \(C_L\) since that would give an \(L\)-point. If the map from its normalization has degree at least two, its genus is at least \(2g-1\) by Riemann--Hurwitz. Otherwise the normalization maps isomorphically to \(C_L\), and its image in \(Y_L\) is the image of a section. Conversely a section gives genus \(g\le2g-2\).

Let \(L\) be a directed union of number fields in \(\mathcal L\). The cubic point of \(C\) stays of degree three. Indeed a root of its irreducible cubic would already lie in some finite stage. No point of degree prime to three can appear on \(C\), since a finite extension of \(L\) carrying such a point and the point itself descend to a common stage. For example, use the coefficients of a minimal polynomial and the coordinates of the point in a power basis. Proposition~\ref{p:inv} gives the index of \(Y_L\).

The finitely many roots witnessing success descend to a common finite stage, so a section exists in that case. Conversely, a compression descends by using the finitely many coefficients defining the rational map and invariance of its image dimension under field extension. It forces success at a finite stage. This proves the assertions for \(\cdim\), \(d\) and sections. The same normalization argument handles closed curves. Finally, any finite subextension of \(\Q^{(2)}\) lies in a finite multiquadratic extension and has degree a power of two. Each subfield is thus a directed union as above. Apply Theorem~\ref{t:depth} with \(D=2\) to \(Y\) on failure and to \(C\) on success.
\end{proof}

\begin{example}[The same prime-local invariants over one field]\label{ex:same}
For every \(L\in\mathcal L\), Proposition~\ref{p:inv} gives
\[
 \cdim_p(Y_L)=\cdim_p(C_L)=
 \begin{cases}
  1 & p=3,\\
  0 & p\ne3 .
 \end{cases}
\]
For \(p\ne3\) use a cubic point. For \(p=3\) any finite set of closed points of \(C_L\) still has all residue degrees divisible by three over the regular extension \(L(C)/L\). It cannot support a zero-cycle of degree prime to three there.

For example, in the family for \(Z^2-A\), choose fibers for the lists \(\varnothing\) and \(\{2\}\). Over the \emph{same} field \(L=\Q(\sqrt2)\) their ordinary canonical dimensions are \(n\) and \(1\), respectively. Yet their indices, all canonical \(p\)-dimensions and the restriction kernels of Proposition~\ref{p:inv} agree after every common extension of \(L\).
\end{example}

\section{Which extensions detect a change?}\label{sec:applications}

\subsection{Finite evidence in multiquadratic fields}

Encode quadratic fields by their signed squarefree radicands. In Corollary~\ref{c:quad} the set of fields permitting a compression can be c.e.-complete under computable many-one reductions. Take a c.e.-complete set \(I\subseteq\N\) and list the primes \(p_i\) with \(i\in I\). The test \(i\mapsto\Q(\sqrt{p_i})\) gives hardness. More generally the successful fields in \(\mathcal L\), encoded by defining polynomials, are c.e.\ for each fixed list by enumerating rows and factoring over the given field. This needs no algorithm for choosing the geometric data of the construction.

For \(S\subseteq\N\) put
\[
  L_S=\Q\big(\sqrt2,\sqrt{p_i}:i\in S\big).
\]
Here the \(p_i\) are again the odd primes in increasing order.

\begin{corollary}\label{c:multi}
As \(X/\Q\) ranges over smooth projective geometrically integral varieties of positive dimension, the sets
\(\{S:\cdim(X_{L_S})<\dim X\}\) are exactly
\[
 \{S\subseteq\N:\ \text{some }I\in\mathcal I\text{ satisfies } I\subseteq S\},
\]
where \(\mathcal I\) is a c.e.\ list of finite subsets of \(\N\). Every such set can be realized by a fiber \(Y\) of the single quadratic-test family of dimension twelve. It is simultaneously the set where \(\gamma(P_{Y_{L_S}})=1\) and where \(P_{A_{L_S}}=P_{Y_{L_S}}\) for one projective \(A\to Y\).
\end{corollary}
\begin{proof}
A compression descends to \(L_I\) for some finite \(I\subseteq S\) and persists under extension. To enumerate the successful \(I\), fix a projective embedding of \(X\) over \(\Q\). Enumerate in parallel all triples consisting of a finite \(I\), a tuple of rational functions on \(X_{L_I}\) of the required length and a homogeneous polynomial over \(L_I\). Discard tuples with a zero denominator or with every coordinate zero. Check that the tuple satisfies the equations of \(X\), and that the polynomial vanishes on the tuple but not identically on \(X_{L_I}\). These tests use number-field arithmetic and ideal membership. A passing triple gives a rational self-map with proper image closure. Conversely any proper image closure admits such a separating polynomial. This enumeration never waits for a negative search to terminate.

Conversely enumerate \(a_I=2\prod_{i\in I}p_i\) and use \(Z^2-A\) in Theorem~\ref{t:main}. Even \(I=\varnothing\) gives a nonsquare. Independence of the prime square classes gives \(\sqrt{a_I}\in L_S\) precisely for \(I\subseteq S\), first for finite \(S\) by multiquadratic Galois theory and then by descent. Theorem~\ref{t:depth} for \(D=2\) supplies the single comparison scheme, including the witness \(L_S(Y)\) whenever equality fails.
\end{proof}

\subsection{A sparse sequence suffices for depth queries}

\begin{corollary}\label{c:sparse}
For every total computable \(f:\N\to\N\) there is a computable sequence \(M_i\in\mathcal L\) of degrees \(d_i\) with \(d_{i+1}>\max\{d_i,f(d_i)\}\). Given \(K\in\mathcal L\), a bound \(D\) and a cutoff \(h\), one can compute \(i>h\) such that \(\gamma(P_{Y_K})=\gamma(P_{Y_{M_i}})\) simultaneously for all rational fibers in Theorem~\ref{t:main} with \(\max_j\deg_Z G_j\le D\).
\end{corollary}
\begin{proof}
Enumerate presentations of fields \(K\in\mathcal L\) with infinite repetition. At each step choose a prime \(\ell>\max\{3,[K:\Q]\}\) large enough for \(\ell[K:\Q]\) to meet the growth condition. Find a prime \(q\equiv1\bmod\ell\) by search, using Dirichlet's theorem. Compute the degree-\(\ell\) subfield of \(\Q(\zeta_q)\) by taking invariants under the subgroup of index \(\ell\). Its compositum \(M_i\) with \(K\) has degree \(\ell\) over \(K\) by coprimality.

Choose an occurrence of \(K\) after the cutoff with \(\ell>D\), possible by growth. Any root in \(M_i\) of a nonzero polynomial over \(K\) of degree at most \(D\) has degree dividing \(\ell\), hence belongs to \(K\). Every row retains its truth value. Apply \eqref{eq:profile}.
\end{proof}

The query asks for the depth over \(M_i\). Even all number-field point answers together cannot replace it, since they are the same for the empty list and every other list in the family.

\begingroup
\small
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\endgroup

\end{document}